\documentclass[11pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,amsthm}
\usepackage[expansion=true,protrusion=true]{microtype}
\usepackage[inner=26mm,outer=26mm,top=26.7mm,bottom=28.7mm,headheight=22.2pt,headsep=6.6mm,footskip=7.3mm]{geometry}
\usepackage{xcolor,booktabs,fancyhdr,titlesec}
\usepackage{hyperref}
\definecolor{ink}{HTML}{172432}
\definecolor{navy}{HTML}{183653}
\definecolor{teal}{HTML}{006B61}
\definecolor{ruleblue}{HTML}{8299A8}
\hypersetup{colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal,
  pdftitle={Orders of random subgroups of the symmetric group},
  pdfsubject={Local probabilities and residue classes in Erdős problem 1163. Revised December 27, 2026},
  pdfauthor={Adam Henriksson},pdfdisplaydoctitle=true,bookmarksnumbered=true}
\newcommand{\running}{\sffamily\small\color{navy}Orders of random subgroups of the symmetric group}
\newcommand{\pnumber}{\sffamily\small\color{teal}\thepage}
\renewcommand{\headrulewidth}{.36pt}
\renewcommand{\headrule}{\vskip1.2pt\nointerlineskip\hbox to\headwidth{\color{ruleblue}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\pnumber}\renewcommand{\headrulewidth}{0pt}}
\fancypagestyle{contact}{\fancyhf{}\fancyhead[LE,RO]{\pnumber}\fancyhead[LO,RE]{\running}%
  \fancyfoot[L]{{\sffamily\fontsize{7.1}{8.5}\selectfont\color{navy}adam@airxiv.io}}}
\titleformat{\section}{\normalfont\sffamily\Large\bfseries\color{navy}}{\thesection.}{.62em}{}
\titlespacing*{\section}{0pt}{15pt plus 3pt minus 2pt}{7pt plus 1pt minus 1pt}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}
\newcommand{\ep}{\varepsilon}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\ii}{\mathrm i}
\newcommand{\ind}{\mathbf 1}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\real}{\operatorname{Re}}
\newcommand{\imag}{\operatorname{Im}}
\newcommand{\wt}{\widetilde}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\markit}[1]{\par\addvspace{5pt}\noindent{\color{navy}\bfseries #1}\enspace\ignorespaces}
\newcommand{\fn}[1]{{\fontsize{9.5}{11}\selectfont\texttt{#1}}}
\newtheoremstyle{front}{7pt plus 1pt minus 1pt}{6pt plus 1pt minus 1pt}{\normalfont}{}{\bfseries\color{navy}}{.}{.45em}{}
\theoremstyle{front}
\newtheorem{thm}{Theorem}
\newtheorem{lem}{Lemma}
\newtheorem{prop}{Proposition}
\newcommand{\opening}{%
  \thispagestyle{first}
  \vspace*{-2.3pt}
  \begingroup\centering
  {\microtypesetup{expansion=false,protrusion=false}\sffamily\bfseries\fontsize{17.065}{21}\selectfont\color{navy}%
    Orders of random subgroups of the symmetric group\\
    {\mdseries\fontsize{14.35}{18}\selectfont Local probabilities and residue classes in Erd\H os problem 1163}\par}
  \vspace{14pt}
  {\fontsize{12.2}{14.3}\selectfont\color{navy}Adam Henriksson\par}
  \vspace{2.3pt}
  {\sffamily\small\color{teal}Revised December 27, 2026\par}
  \endgroup
  \vspace{22.4pt}}
\AtBeginDocument{\color{ink}
  \setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
  \setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
  \setlength{\abovedisplayshortskip}{3pt plus 2pt}
  \setlength{\belowdisplayshortskip}{4pt plus 2pt minus 1pt}}
\begin{document}
\opening

{\fontsize{10.75}{13.28}\selectfont
\noindent\textbf{\color{navy}Abstract.}
Choose a subgroup $H$ uniformly from the subgroups of the symmetric group $S_n$. We determine the leading error in a rounded Gaussian approximation to the order of $H$. In total variation it is asymptotic to $C_\ep/(48n)^{1/4}$, where $\ep$ is the parity of $n$. We give both constants and a correction with error $O(\sqrt{\log n}/\sqrt n)$ uniformly over all sets of orders. We locate the most likely orders and show that the exponent of two in $|H|$ is asymptotically uniform modulo $q$ exactly when $q=o(n^{1/4})$. For $q\sim b n^{1/4}$, the limiting distance from uniformity increases strictly from zero to one as $b$ runs from zero to infinity. We present a computer-assisted proof, verified in Lean. The results have not been independently reviewed.\par}
\vspace{7pt}

\section{The distribution of the order}\label{intro}
Erd\H os and Tur\'an asked for a statistical description of the arithmetic structure of the orders of subgroups of $S_n$ \cite[Problem 5.74]{budapest}. The question leaves the sampling rule open \cite{bloom}. Here each subgroup has the same probability. In particular, distinct conjugates count separately.

Write $X=v_2(|H|)$ and $Y=|H|/2^X$. Put $R=\fl{n/2}$ and $\ep=n-2R$. For $n\ge2$ define $r>0$ and $m$ by
\begin{equation}\label{saddle}
 R=\frac r2+\frac{r^2}3+\frac{r^4}{96},
 \qquad m=\frac{3R}{4}+\frac{r^2}{24}-\frac r8 .
\end{equation}
Thus $r^4/n\to48$. Let $U$ have density $g(x)=\sqrt{12/\pi}\,e^{-12x^2}$ and put
\[
 K=K_n(U),\qquad K_n(x)=\max\{0,\fl{m+rx+1/2}\}.
\]
In odd degree the law of $3^\ep 2^K$ \cite{first} assigns no mass to powers of two. These orders account for most of the approximation error in that case.

\begin{thm}\label{law}
For $s=0,1$ put
\begin{equation}\label{poly}
 A_s(x)=24x^3+9x^2-(3+6s)x-\frac38 .
\end{equation}
For a set $B$ of positive integers write $I_s=\ind_{\{3^s2^K\in B\}}$. Uniformly in $B$,
\begin{equation}\label{signedlaw}
 \Pr(|H|\in B)=\E I_\ep+
 \frac1r\,\E\big[A_\ep(U)I_\ep+6\ep(I_0-I_\ep)\big]+O\left(\frac{\sqrt{\log r}}{r^2}\right).
\end{equation}
With $\TV$ denoting the supremum of the absolute difference of probabilities over sets,
\begin{equation}\label{tvlaw}
 \TV\big(\mathcal L(|H|),\mathcal L(3^\ep2^K)\big)
 =\frac{C_\ep}r+O\left(\frac{\sqrt{\log r}}{r^2}\right),\quad C_s=\int_{\R}(6s-A_s(x))_+\,g(x)\dd x .
\end{equation}
Both constants satisfy $C_s>6s$.
\end{thm}

Numerically $C_0\simeq0.23087$ and $C_1\simeq6.00070$. In odd degree the powers of two have probability $6/r+O(r^{-2})$. The small excess of $C_1$ over six comes from the distribution of the orders divisible by three.
\clearpage
\section{Individual orders and residue classes}\label{statements}
Call $s$ admissible if $s=0$ or if $s=1$ and $n$ is odd. Write
\[
 w_s=\Pr(Y=3^s),\qquad p_s(k)=\Pr(X=k\mid Y=3^s),\qquad k\in\Z .
\]
The conditional probabilities are defined for all sufficiently large $n$. We take $p_s(k)=0$ for $k<0$. The estimates are uniform in admissible $s$.

\begin{thm}\label{local}
The probability that $Y$ lies outside $\{3^s:0\le s\le\ep\}$ is $o(n^{-a})$ for every fixed $a>0$. In odd degree,
\begin{equation}\label{odds}
 w_0=\frac6{r+6}+O(r^{-3}),\qquad w_1=\frac r{r+6}+O(r^{-3}).
\end{equation}
For $x_k=(k-m)/r$ we have
\begin{equation}\label{atoms}
 r p_s(k)=g(x_k)\big(1+A_s(x_k)/r\big)+E_s(k),
\end{equation}
where, uniformly in $j,k\in\Z$,
\begin{equation}\label{smooth}
 |E_s(k)|=O(r^{-2}),\qquad
 |E_s(k)-E_s(j)|=O\big((1+|k-j|)r^{-3}\big).
\end{equation}
Every maximizer $k$ of $p_s$ satisfies
\begin{equation}\label{mode}
 \left|k-m+\frac{1+2s}{8}\right|\le\frac12+O(r^{-1}),\qquad
 r p_s(k)=g(0)\left(1-\frac{3}{8r}\right)+O(r^{-2}).
\end{equation}
For all sufficiently large $n$ the most likely orders are precisely $3^\ep2^k$ with $k$ maximizing $p_\ep$.
\end{thm}

Thus the rounding centres are $m-1/8$ for powers of two and $m-3/8$ for three times a power of two. Outside an $O(r^{-1})$ neighbourhood of the half-integers the nearest integer to the centre is the unique mode. The error in the first estimate of \eqref{smooth} alone would be too large to distinguish adjacent integers near the maximum.

\begin{thm}\label{residue}
Let $P$ denote the law of $X$ or its conditional law given $Y=3^s$ for admissible $s$. For an integer $q\ge1$ put
\[
 D(q,a)=qP(a+q\Z)-1,\qquad
 V(q)=\frac1q\sum_{a=0}^{q-1}D(q,a)_+.
\]
Here $V(q)$ is the total variation distance from uniformity. For varying $q$ and $s$,
\begin{equation}\label{cutoff}
 \max_{0\le a<q}|D(q,a)|\to0
 \quad\Longleftrightarrow\quad V(q)\to0
 \quad\Longleftrightarrow\quad q=o(n^{1/4}).
\end{equation}
Let $t_j$ represent $2\pi j/q$ in $(-\pi,\pi]$, put $u_j=rt_j$ and let $k_0=\fl{m+1/2}$. Both $\max_a|D(q,a)|$ and $D(q,k_0)$ equal
\begin{equation}\label{maxmod}
 \sum_{j=1}^{q-1}\exp\left(-\frac{u_j^2}{48}-\frac{u_j^2}{64r}\right)
 +O\left(\frac{q}{r^3}e^{-r^2/(32q^2)}+q\Delta_n\right),
\end{equation}
where $\Delta_n\ge0$ is independent of $q$ and satisfies $n^a\Delta_n\to0$ for every fixed $a>0$.
\end{thm}

For small $q$ we have the simpler bound
\begin{equation}\label{simple}
 |D(q,a)|\le \frac{16}{\exp(r^2/(4q^2))-1}+q\Delta_n .
\end{equation}
For $q$ of order $r$, the first summand in \eqref{maxmod} stays bounded away from zero, so the residue of $k_0$ detects the failure of uniformity. Theorem~\ref{wrap} gives $V(q)$ throughout the transition.
\clearpage
\section{Counting subgroups}\label{counting}
Roney-Dougal and Tracey \cite{rt} studied the structure of a uniform subgroup and obtained the leading term $n^2/16$ for the logarithm to base two of the subgroup count. Write $f(n)$ for that count and $G_R$ for the number of linear subspaces of $\mathbb F_2^R$. Sarid \cite{sarid} gives the asymptotic $f(n)\sim L_n$, where
\begin{equation}\label{benchmark}
 L_n=n!\,G_R[y^R](1+y/6)^\ep
       \exp\left(y/2+y^2/6+y^4/384\right).
\end{equation}
Here $[y^R]$ denotes coefficient extraction. Marquardt \cite[\S\S9.6--9.7]{notes} anticipated the dependence on parity and the correction to the centre in even degree.

The first version of this paper \cite{first} assumed the upper bound $\limsup f(n)/L_n\le1$ and obtained convergence in total variation to the rounded law. The counting argument below uses the proof of the relative asymptotic in \cite{p2}. Plasma AI \cite{p3} established the parity law for $Y$, a Gaussian limit for $X$ and convergence in total variation to the finite model below. The local limit in the counting project applies to configurations. Its transfer theorem \cite{localtransfer} uses an exponentially small relative error in the count, as stated by Sarid \cite{sarid}. For the present argument it suffices to retain estimates of arbitrary polynomial order in the Lean counting proof. We need this precision when we condition on the less frequent value $Y=1$ in odd degree.

Large prime divisors are treated separately in \cite{primes}. For such rare events a small absolute error can give little information about the relative error.

\markit{The finite model.}
The labelled configurations in \cite{sarid,p2,p3} have the following orbit types. The columns give the size of the normalizer in the symmetric group on one orbit, the dimension of a binary quotient and the order of its kernel. In odd degree there is either one fixed point or one orbit of the last type.
\begin{center}
\begin{tabular}{@{}clcrrr@{}}
\toprule
Size & Group & Count & $|N|$ & Dimension & Kernel order\\
\midrule
2 & cyclic & $A$ & 2 & 1 & 1\\
4 & dihedral of order eight & $D$ & 8 & 2 & 2\\
4 & regular Klein four-group & $V$ & 24 & 2 & 1\\
8 & extraspecial $2^{1+4}_{+}$ & $T$ & 384 & 4 & 2\\
3 & symmetric & $s$ & 6 & 1 & 3\\
\bottomrule
\end{tabular}
\end{center}
The binary quotients are the Frattini quotients on the first four rows and the sign quotient on the last row. Their dimensions add to $R$. Given the orbit data, take a uniform subspace of their direct sum and let $J$ be its dimension. The inverse image of the subspace has order
\begin{equation}\label{modelorder}
 3^s2^{J+D+T},\qquad A+2(D+V)+4T+s=R .
\end{equation}
Call a configuration full if the subspace projects onto each local quotient. In this case the inverse image induces the prescribed group on each orbit, by the Frattini property on the first four rows and since it contains the alternating group on the last. The subgroup determines its orbits, the local groups and then the subspace. Thus full configurations give distinct subgroups \cite{p2}. The probability model uses all configurations.

For fixed counts the number of configurations is
\[
 \frac{n!\,G_R}{2^A A!\,8^D D!\,24^V V!\,384^T T!\,6^s}.
\]
Summing over \eqref{modelorder} gives \eqref{benchmark}.
\clearpage
There is a useful way of sampling these counts. Take independent Poisson variables $A,D,V,T$ with respective means
\begin{equation}\label{rates}
 \frac r2,\qquad \frac{r^2}8,\qquad \frac{r^2}{24},\qquad \lambda=\frac{r^4}{384}.
\end{equation}
In odd degree choose $s$ independently with odds $r:6$ in favour of $s=1$. In even degree take $s=0$. Now condition on the equation in \eqref{modelorder}. Every term in the joint mass contains the same power $r^R$, leaving the weights just computed. The choice of subspace is independent of these variables.

Write $\wt w_s$ for the resulting probability of $s$. For fixed $s$ put $L=A+2(D+V)+s$ and write $\wt P_s$ for the law of $J+D+T$ given $L+4T=R$. Define
\begin{equation}\label{dens}
 M=\Pr(T=\fl{\lambda}),\qquad b_s=\Pr(L+4T=R)/M .
\end{equation}
The probabilities on the right are taken before conditioning. In odd degree $\wt w_0:\wt w_1=6b_0:rb_1$. We will see that $4b_s=1+O(r^{-2})$.

\begin{lem}\label{transfer}
There are nonnegative sequences $\ell_n$ and $\delta_n=12n\ell_n$ tending to zero faster than any inverse power of $n$ such that the following hold. The probabilities of every set of orders under uniform subgroup sampling and under the configuration model differ by at most $\ell_n$. For all sufficiently large $n$ and all $F\subseteq\Z$,
\begin{equation}\label{transferbound}
 \left|\Pr(X\in F\mid Y=3^s)-\wt P_s(F)\right|\le\delta_n .
\end{equation}
\end{lem}

\begin{proof}
Let $I_n$ be the fraction of configurations with a failed projection and $O_n$ the number of subgroups outside the image of the full configurations. Put $\beta_n=f(n)/L_n$. We use two estimates from the counting proof \cite{p2}. The first is
\[
 I_n\le80(R+1)2^{-\fl{R/4}} .
\]
For each positive integer $h$ there is $B_h$ such that eventually
\begin{equation}\label{rec}
 \frac{O_n}{L_n}\le \frac{B_h}{(n+1)^h}\left(1+\sum_{j=0}^n \beta_j\right).
\end{equation}
This is stronger than the qualitative asymptotic $\beta_n\to1$. To obtain \eqref{rec}, use the intermediate estimates in \cite{p2} as follows. Fix the orbit cutoff from the large transitive orbit estimate. The contribution from orbits at least this large is bounded by an exponentially small factor times the parenthesis in \eqref{rec}. In the bounded range, the even-degree estimate combines the binary and the remaining orbit estimates. At this stage each of the two bounds holds for every fixed $h$. The odd-degree reduction uses that family of even-degree bounds, with the sum ending at $n-1$. Enlarging the sum to $n$ and adding the two constants gives \eqref{rec} in either parity. The precise combination of the counting lemmas is given in \fn{Frontier.lean}.

Since $\beta_j$ is bounded, \eqref{rec} with $h>a+1$ gives $O_n/L_n=o(n^{-a})$. Take $\ell_n=I_n+O_n/L_n$. The matched configurations and subgroups have the same order. Their number is $(1-I_n)L_n=f(n)-O_n$. Matching the common mass gives error at most $I_n+\max(0,\beta_n-1)\le\ell_n$.

Finally $b_s\to1/4$ \cite{p2}, so $\wt w_s\ge 1/(3r)$ eventually. As $r\le n$, we have $w_s\ge 1/(6n)$. Apply the preceding estimate to the joint event and to $Y=3^s$ separately. Division by $w_s$ gives an error of at most $2\ell_n/w_s$, proving \eqref{transferbound}.
\end{proof}
\clearpage
\section{Removing the conditioning}\label{fourier}
Both four-point orbit types contribute two to $R$. Only the dihedral type contributes to $D+T$. It is this difference that gives a bound for the characteristic function on the whole period.

Let $\varphi_s(t)$ be the characteristic function of $\wt P_s$ and $B_R(t)=\E e^{\ii tJ}$. In the independent model \eqref{rates}, $N=D+V$ has mean $r^2/6$ and, given $N$, the distribution of $D$ is binomial with parameters $N$ and $3/4$. Put
\[
 h(t)=\tfrac14(1+3e^{\ii t}),\quad
 C(L)=\ind_{\{L\equiv R\pmod4\}},\quad
 W(L)=\frac{\Pr(T=(R-L)/4)}{M},
\]
where the last probability is evaluated at fixed $L$ and is zero for a negative or nonintegral argument. Since $M$ is a modal mass, $0\le W\le C$. With $L=A+2N+s$ we obtain
\begin{equation}\label{joint}
 H_s(t)=\E\!\left[h(t)^N e^{\ii t(R-L)/4}W(L)\right],
 \qquad b_s\varphi_s(t)=B_R(t)H_s(t).
\end{equation}
In particular $H_s(0)=b_s$. From $|h(t)|^2=1-\frac38(1-\cos t)$,
\[
 |h(t)|\le 1-\tfrac3{16}(1-\cos t),\qquad
 \E|h(t)|^N\le \exp\big(-r^2(1-\cos t)/32\big).
\]
Throughout the proof take $|t|\le\pi$, $u=rt$ and $\alpha=(u/(8\pi))^2$. Since $b_s\ge1/8$ eventually and $1-\cos t\ge2t^2/\pi^2$,
\begin{equation}\label{decay}
 |\varphi_s(t)|\le 8\exp\big(-u^2/(16\pi^2)\big)=8e^{-4\alpha}.
\end{equation}

\markit{The eight-point orbits.}
The Poisson mass estimate in \cite{p2} gives
\begin{equation}\label{wiggle}
 \E(C-W)\le
 \frac{\E\big[(L-(R-4\lambda))^2\big]/8+2}{\lambda}
 \le \frac{1536}{r^2}\quad(r\ge1).
\end{equation}
Indeed, for $a=(R-L)/4$ integral, compare the mass at $a$ with that at $\fl\lambda$. For $a\ge0$ their ratio is a product of successive ratios towards $a$, each at most one. There are at most $|a-\lambda|+1$ factors, each differing from one by at most $|a-\lambda|/\lambda$. Thus $\lambda(1-W)\le2(a-\lambda)^2+2$, also valid for $a<0$. For the last inequality in \eqref{wiggle}, use \eqref{saddle} and $\E[(L-(R-4\lambda))^2]=r/2+2r^2/3+s^2\le8(1+r^2)$.

To keep the decay in $t$, split at $N=r^2/16$. The preceding bound on $|h|$ gives
\begin{equation}\label{tail}
 |h(t)|^N\le e^{-\alpha}+e^{r^2/16-N},\qquad
 \E e^{r^2/16-N}\le e^{-r^2/48}\le\frac{192}{r^2}e^{-\alpha}.
\end{equation}
The second estimate uses $e^{-1}\le1/2$ and $\alpha\le r^2/64$. By \eqref{wiggle} and \eqref{tail}, replacing $W$ by $C$ in \eqref{joint} changes $H_s$ by at most $1728\,r^{-2} e^{-\alpha}$.

\markit{The congruence modulo four.}
Insert $4C(L)=\sum_{\zeta^4=1}\zeta^{L-R}$. For $\zeta\ne1$, the factor obtained by averaging over $A$ has absolute value
\[
 \exp\left(\tfrac r2\big(\real(\zeta e^{-\ii t/4})-1\big)\right)\le e^{-r/10}.
\]
In fact $\real(\zeta e^{-\ii t/4})\le 1/\sqrt2<4/5$. Using \eqref{tail} and $e^{-r/10}\le400/r^2$, the three terms together have absolute value at most
\[
 3e^{-r/10}\E |h(t)|^N\le (1200+576)r^{-2} e^{-\alpha}.
\]
The term for $\zeta=1$ is obtained by averaging over the two independent Poisson variables $N$ and $A$. It is
\begin{equation}\label{F}
 F_s(t)=e^{\ii(R-s)t/4}
 \exp\left\{\frac{r^2}6\big(h(t)e^{-\ii t/2}-1\big)
              +\frac r2\big(e^{-\ii t/4}-1\big)\right\}.
\end{equation}
It follows that
\begin{equation}\label{four}
 |4H_s(t)-F_s(t)|\le 8688\,r^{-2}e^{-\alpha}.
\end{equation}
\clearpage
At $t=0$ this proves $|4b_s-1|\le8688/r^2$. The probability estimate in Lemma~\ref{transfer} and the ratio $6b_0:rb_1$ now give \eqref{odds}. For instance,
\[
 \left|\wt w_0-\frac6{r+6}\right|
  =\frac{6r|b_0-b_1|}{(6b_0+rb_1)(r+6)}=O(r^{-3}).
\]
In even degree $1-w_0\le\ell_n$. In either parity the total probability of the excluded odd parts is at most $\ell_n$.

Putting $\Psi_s(t)=B_R(t)F_s(t)$ and applying \eqref{decay} and \eqref{four} to
$\varphi_s-\Psi_s=(1-4b_s)\varphi_s+B_R(4H_s-F_s)$ gives
\begin{equation}\label{proxy}
 |\varphi_s(t)-\Psi_s(t)|\le 78192\,r^{-2}e^{-\alpha}.
\end{equation}
This form is useful when one wishes to keep the exact distribution of the dimension of the random subspace.

\markit{The random dimension.}
If $c_j$ is the number of $j$-dimensional subspaces then
\[
 c_{j+1}(2^{j+1}-1)=c_j(2^{R-j}-1).
\]
One obtains this identity by counting nested subspaces of dimensions $j$ and $j+1$. The distribution is symmetric about $R/2$. Comparing successive terms on either side of the centre gives $\Pr(|J-R/2|\ge l)\le4\cdot2^{-l}$ for integers $l\ge0$ \cite{p2}. Hence
\[
 \E(J-R/2)^2\le4\sum_{l\ge0}(2l+1)2^{-l}=24.
\]
By symmetry and $1-\cos v\le v^2/2$,
\begin{equation}\label{rank}
 |B_R(t)-e^{\ii Rt/2}|\le12t^2 .
\end{equation}

\section{The local expansion}\label{edge}
With $u=rt$, put
\[
 d_s(u)=-\frac{u^2}{64}-\ii\left(\frac{su}{4}+\frac{u^3}{576}\right),\qquad
 \mathcal E_s(t)=e^{\ii mt-u^2/48}\left(1+\frac{d_s(u)}r\right).
\]
The term $-u^2/64$ comes from the two-point orbits. The linear term accounts for the choice of odd part, and the cubic term for the unequal frequencies of the two four-point actions.

\begin{prop}\label{edgeprop}
For $|t|\le\pi$ and all sufficiently large $n$,
\begin{equation}\label{edgeineq}
 |\varphi_s(t)-\mathcal E_s(t)|\le C r^{-2} e^{-\alpha},
 \qquad C=78192+17\cdot2048^4 .
\end{equation}
\end{prop}
\begin{proof}
Put $P(u)=(1+u^2)^2$. By \eqref{F}, $e^{\ii Rt/2}F_s(t)=\exp(\ii mt+Z)$, where
\begin{align*}
 Z={}&\frac{r^2}{8}(e^{\ii t/2}-1)+\frac{r^2}{24}(e^{-\ii t/2}-1)
 +\frac r2(e^{-\ii t/4}-1)\\
 &-\ii t\left(\frac{r^2}{24}-\frac r8+\frac s4\right).
\end{align*}
Expand the first two exponentials through degree three and the third through degree two. The terms of degrees one, two and three which remain are
\[
 -\frac{\ii st}{4},\qquad -\frac{r^2t^2}{48}-\frac{rt^2}{64},
 \qquad -\frac{\ii r^2t^3}{576}.
\]
The respective remainder bounds $10|t/2|^4$ and $10|t/4|^3$ for the exponentials give
\begin{equation}\label{logbound}
 |Z+u^2/48-d_s(u)/r|\le P(u)/r^2,\qquad |d_s(u)|\le P(u).
\end{equation}
\clearpage
These inequalities will be used with the decay of the exponentials. Indeed
\[
 \real Z\le-\tfrac{r^2}6(1-\cos(t/2))\le-4\alpha,\qquad
 -u^2/48\le-4\alpha,\qquad \real d_s(u)\le0 .
\]
When $\real z,\real w\le a$, integration on the segment from $w$ to $z$ gives $|e^z-e^w|\le 2e^a|z-w|$. Also $|e^v-1-v|\le3|v|^2$ for $\real v\le0$. Use the first bound with $z=Z$, $w=-u^2/48+d_s(u)/r$, and the second with $v=d_s(u)/r$. This gives
\[
 \left|e^Z-e^{-u^2/48}\left(1+\frac{d_s(u)}r\right)\right|
 \le 5P(u)^2 r^{-2}e^{-4\alpha}.
\]
The error in \eqref{rank}, multiplied by $|F_s(t)|$, is at most $12P(u)^2 r^{-2}e^{-4\alpha}$. Finally, $1+u^2\le2048e^{\alpha/2}$, so $P(u)^2 e^{-4\alpha}\le2048^4 e^{-\alpha}$. Combine these estimates with \eqref{proxy}.
\end{proof}

\markit{Inversion.}
For $\wt p_s(k)=\wt P_s(\{k\})$ the inversion formula on the integers gives
\[
 2\pi r\,\wt p_s(k)=\int_{\R} G_s(u)e^{-\ii x_k u}\dd u,\quad
 G_s(u)=\ind_{\{-\pi r<u\le\pi r\}}\,e^{-\ii m u/r}\varphi_s(u/r).
\]
Subtract $e^{-u^2/48}(1+d_s(u)/r)$ from $G_s(u)$. By \eqref{edgeineq} the difference has absolute value at most $Cr^{-2} e^{-(u/(8\pi))^2}$ on the interval. This bound holds off the interval as well, since $|u|\ge r$ there and $r^2(1+P(u)/r)\le2P(u)^2$ for $r\ge1$.

The inverse transform of $e^{-u^2/48}$ is $g$. For the three nonconstant terms one may differentiate the Gaussian integral
\[
 \frac1{\sqrt{48\pi}}\int_{\R} e^{-u^2/48+zu}\dd u=e^{12z^2}
\]
at $z=-\ii x$. The first three derivatives, divided by $e^{12z^2}$, are $24z$, $24+576z^2$ and $1728z+13824z^3$. Substitution gives
\[
 \frac1{2\pi}\int_{\R}e^{-u^2/48}d_s(u)e^{-\ii xu}\dd u=g(x)A_s(x).
\]
This proves \eqref{atoms} in the model. In the difference between two errors the extra factor has absolute value at most $|u||k-j|/r$. Thus, writing
\[
 L_*=\frac{C}{2\pi}\int_{\R}(1+u^2)e^{-(u/(8\pi))^2}\dd u,
\]
the two bounds for the model errors are $L_*/r^2$ and $L_*|k-j|/r^3$. By Lemma~\ref{transfer}, passing to $p_s$ costs at most $r\delta_n$ in each scaled probability. This proves \eqref{smooth}.

\markit{The mode.}
Put $b=k-m$, $B=1-3/(8r)$ and
\[
 F(b)=e^{-12(b/r)^2}\big(1+A_s(b/r)/r\big).
\]
We first show that $b$ is bounded at every maximum of $p_s$. For $r\ge1$,
\begin{equation}\label{coarse}
 r^2\big(F(b)-B\big)(1+b^2/r^2)\le42|b|-b^2/2 .
\end{equation}
Indeed, with $y=b/r$, the polynomial $A_s(y)+3/8$ has absolute value at most $42|y|(1+y^2)$. Use $e^{-12y^2}(1+y^2)^2\le1$ for this term and $B\ge1/2$ for the remaining term $B(e^{-12y^2}-1)$.

Take $j$ nearest to $m-d$, where $d=(1+2s)/8$, and put $c=j-m$. Then $|c|\le1$ and $F(c)=B+O(r^{-2})$. Comparing $p_s(k)$ at a maximum with $p_s(j)$ using \eqref{smooth} gives $r^2(F(b)-B)\ge -B_0$ for an absolute $B_0$. By \eqref{coarse},
\[
 (1/2-B_0/r^2)b^2\le42|b|+B_0 ,
\]
which bounds $|b|$ as claimed.

\clearpage
For bounded $b$, Taylor expansion gives
\[
 r^2(F(b)-B)=-12b^2-(3+6s)b+O(r^{-1}).
\]
Now use the second estimate of \eqref{smooth} to compare $k$ with $j$ once more. Since $|k-j|$ is bounded, completing the square gives
\[
 (b+d)^2\le(c+d)^2+O(r^{-1})\le\tfrac14+O(r^{-1}).
\]
This proves \eqref{mode}, including the height estimate by \eqref{atoms}.

The mass at an order $3^s2^k$ is $w_s p_s(k)$. The largest such mass for $s=\ep$ is asymptotic to $g(0)/r$. In odd degree every individual power of two has probability $O(r^{-2})$ by \eqref{odds} and \eqref{mode}. Each order outside the admissible choices has probability at most $\ell_n$. This finishes the proof of Theorem~\ref{local}.

\section{The error in total variation}\label{variation}
A pointwise error of order $r^{-3}$ in a probability would be small enough to sum over $O(r)$ consecutive integers. For a uniform estimate on arbitrary sets we have to control the rest of the lattice as well. We do this by estimating only the deficit of the local probabilities.

Fix $s$. For real $x$ put
\[
 j(x)=\fl{m+rx+1/2},\qquad y=\frac{j(x)-m}{r},\qquad
 h_n(x)=r\,\wt p_s(j(x)).
\]
Then $|y-x|\le1/(2r)$, $\int_{\R}h_n(x)\dd x=1$, and $h_n$ is constant on each cell $j(x)=k$. Set $f_s=gA_s$ and write
\begin{equation}\label{osc}
 T_n(x)=g'(y)\,r(y-x),\qquad
 R_n(x)=r\big(g(x)-h_n(x)\big)+T_n(x)+f_s(x).
\end{equation}
The integral of $T_n$ on each cell is zero since $y$ is the midpoint. The function is integrable by Gaussian decay. Also $\int_{\R}f_s(x)\dd x=0$ by symmetry and $\E U^2=1/24$. Hence $\int_{\R} R_n(x)\dd x=0$.

\markit{The deficit on a cell.}
Let $\wt E_s(k)$ denote the remainder in \eqref{atoms} with $\wt p_s$ in place of $p_s$. Substitution gives
\begin{align*}
 R_n(x)={}&r\big(g(x)-g(y)-g'(y)(x-y)\big)\\
           &+f_s(x)-f_s(y)-r\wt E_s(j(x)).
\end{align*}
Write $S(x)=1+x^2$. The derivatives $g''$ and $f_s'$ are polynomials times $g$. Their absolute values on the segment from $x$ to $y$ are $O(1/S(x))$ since $S(x)\le3S(z)$ for $|z-x|\le1$. By Taylor's theorem,
\begin{equation}\label{oneside}
 rR_n(x)=-r^2\wt E_s(j(x))+O\big(1/S(x)\big).
\end{equation}
By inversion $r^2|\wt E_s(j(x))|\le L_*$. This suffices for $|x|\le1+\sqrt{\log r}$. Outside this interval $|y|\ge\sqrt{\log r}$ and $r^2\le e^{2y^2}$. The nonnegativity of $h_n$ gives the stronger one-sided estimate
\[
 -r^2\wt E_s(j(x))
 \le r^2g(y)\big(1+|A_s(y)|/r\big)
 \ll e^{-10y^2}(1+y^2)^2\ll 1/S(x).
\]
Thus $r(R_n)_+$ is bounded by an integrable function independent of $n$ plus a constant times the indicator of the central interval. Since $R_n$ has integral zero,
\begin{equation}\label{lone}
 \int_{\R}|R_n(x)|\dd x=2\int_{\R}(R_n(x))_+\dd x
 \ll \frac{\sqrt{\log r}}r.
\end{equation}

\clearpage
\markit{Proof of Theorem~\ref{law}.}
For $F\subseteq\{0,1,\dots\}$ integrate \eqref{osc} over the union of cells on which $K_n(x)\in F$. Truncation at zero joins the cells with $j(x)\le0$, and the integral of $T_n$ still vanishes on the union. Applying \eqref{lone} and Lemma~\ref{transfer} gives, uniformly in $F$,
\begin{equation}\label{conditional}
 \Pr(X\in F\mid Y=3^s)
 =\E\!\left[\ind_{\{K\in F\}}\big(1+A_s(U)/r\big)\right]
 +O\left(\frac{\sqrt{\log r}}{r^2}\right).
\end{equation}
For $s=\ep$ multiply by $w_\ep=1-6\ep/r+O(r^{-2})$. In odd degree the other contribution is $6\E I_0/r+O(r^{-2})$ by \eqref{odds} and \eqref{conditional}. The probability outside these choices is at most $\ell_n$. This proves \eqref{signedlaw}.

For total variation it suffices to maximize the difference $\E I_\ep-\Pr(|H|\in B)$, since complements reverse the sign. Put $\psi(x)=(6\ep-A_\ep(x))g(x)$. By \eqref{signedlaw},
\begin{equation}\label{extreme}
 r\big(\E I_\ep-\Pr(|H|\in B)\big)
 =\int_{\{x:3^\ep2^{K_n(x)}\in B\}}\psi(x)\dd x-6\ep\,\E I_0+
 O\left(\frac{\sqrt{\log r}}r\right).
\end{equation}
The integral is at most $C_\ep$. To approach this value, choose
\[
 B=\{3^\ep2^k:k\ge0,\ \psi(x_k)\ge0\}.
\]
Then $6\ep\,\E I_0=0$. On a cell with $j(x)\ge0$ the loss is at most $|\psi(x)-\psi(y)|\ll1/(rS(x))$, since the sign at the midpoint decides whether to include the cell.

When $j(x)<0$ we have $x\le-m/r+1/(2r)$. As $m/r\to\infty$, eventually both $\psi(x)$ and $\psi(-m/r)$ are positive there. Truncation causes no loss. The integrated error in the choice of cells is therefore $O(1/r)$. This proves \eqref{tvlaw}. Finally $\int_{\R}(6s-A_s(x))g(x)\dd x=6s$, and $A_s(1)>6s$ for both $s$. Continuity gives the strict inequality.\hfill$\square$

\section{Residues of the exponent}\label{cyclic}
Write $D_s$ for $D$ conditional on $Y=3^s$. With $t_j,u_j$ as in Theorem~\ref{residue}, put
\[
 \mathcal S_{q,a}(f)=\sum_{j=1}^{q-1}e^{-\ii a t_j} f(t_j),
 \qquad \rho_{n,q}=\frac{q}{r^3}e^{-r^2/(32q^2)}.
\]
Orthogonality of the $q$th roots of unity and Lemma~\ref{transfer} give
\begin{equation}\label{filter}
 |D_s(q,a)-\mathcal S_{q,a}(\varphi_s)|\le q\delta_n .
\end{equation}
The nonzero frequencies occur at distances $2\pi l/q$ from zero, at most twice for each positive $l$. By \eqref{decay},
\[
 |\mathcal S_{q,a}(\varphi_s)|\le
 16\sum_{l\ge1}e^{-r^2l^2/(4q^2)}
 \le\frac{16}{\exp(r^2/(4q^2))-1},
\]
giving \eqref{simple} with $\delta_n$ in this case. For smaller errors use
\begin{equation}\label{gridsum}
 \sum_{j=1}^{q-1}e^{-(u_j/(8\pi))^2}
 \le 8e\,\frac qr e^{-r^2/(32q^2)} .
\end{equation}
Indeed, for $v=r/(4q)$ and $l\ge1$ we have $v^2l^2\ge v^2/2+vl-1$. Sum the resulting geometric progression and use $e^v-1\ge v$.

\markit{The individual residue classes.}
Equations \eqref{edgeineq}, \eqref{filter} and \eqref{gridsum} give
\begin{equation}\label{class}
 \left|D_s(q,a)-\sum_{j=1}^{q-1}
 e^{\ii(m-a)t_j-u_j^2/48}\left(1+\frac{d_s(u_j)}r\right)\right|
 \le 8eC\rho_{n,q}+q\delta_n .
\end{equation}
\clearpage
The complex modulus in \eqref{class} allows for the unpaired frequency $\pi$ when $q$ is even. By \eqref{proxy} the error for $\mathcal S_{q,a}(\Psi_s)$ is at most $8e\cdot78192\,\rho_{n,q}+q\delta_n$.

\markit{The largest discrepancy.}
Put the correction back in the exponent and write
\[
 V_s(t)=\exp\left(\ii mt-u^2/48+d_s(u)/r\right),\qquad
 b(t)=|V_s(t)|=e^{-u^2/48-u^2/(64r)} .
\]
The bound $|e^v-1-v|\le3|v|^2$ for $\real v\le0$ and the estimate for $P(u)^2e^{-4\alpha}$ in Proposition~\ref{edgeprop} show that
\[
 |D_s(q,a)-\mathcal S_{q,a}(V_s)|\le
  8e(C+3\cdot2048^4)\rho_{n,q}+q\delta_n .
\]
Consequently $\sum_{j=1}^{q-1} b(t_j)$ is an upper bound for $|D_s(q,a)|$ up to the displayed error.

For $a=k_0$ the phase of the summand, before reduction modulo $2\pi$, is
\[
 \theta_j=(m-k_0)t_j+\imag d_s(u_j)/r,\qquad
 |\theta_j|\le 2P(u_j)/r .
\]
Therefore $b(t_j)(1-\cos\theta_j)\le2\cdot2048^4 r^{-2}e^{-(u_j/(8\pi))^2}$. Summing and taking real parts gives \eqref{maxmod}. This argument also explains why the correction in \eqref{maxmod} is independent of the odd part. The dependence on $s$ is in the phase, which only affects the bound at second order.

\markit{Averaging over the odd part.}
Put $w=w_\ep$. Reassign the mass of the excluded odd parts to the conditional law for $s=0$. This changes $D(q,a)$ by at most $2q\ell_n$ and gives $wD_\ep(q,a)+(1-w)D_0(q,a)$. The upper bound and the estimate at $k_0$ have the same main term for both choices of $s$. Thus \eqref{maxmod} and \eqref{simple} hold with $\Delta_n=\delta_n+2\ell_n$.

\section{Total variation on residue classes}\label{circle}
Let $Z=\sqrt{24}\,U$ be standard normal with density $\phi$. For $c>0$ define
\begin{equation}\label{profile}
 \mathcal W(c)=\sup_F\left(\E F(Z)-\frac1c\int_0^c F(x)\dd x\right),
\end{equation}
where $F$ runs over measurable $c$-periodic functions with values in $[0,1]$. This is the total variation distance of $Z$ modulo $c$ from the uniform distribution on the circle of circumference $c$. Indeed, every such $F$ is the integral over $0<t<1$ of the indicators of its level sets $\{F>t\}$.

\begin{thm}\label{wrap}
For the laws in Theorem~\ref{residue}, uniformly in $q\ge1$,
\begin{equation}\label{wrapresult}
 V(q)=\mathcal W(c_n)+O(1/r),\qquad c_n=\frac{\sqrt{24}\,q}{r}.
\end{equation}
The function $\mathcal W$ is a continuous strictly increasing bijection from $(0,\infty)$ onto $(0,1)$, with
\begin{equation}\label{wrapbounds}
 \tfrac12\exp(-2\pi^2/c^2)\le \mathcal W(c)\le1-c\phi(c)<1.
\end{equation}
For each $c>0$, $V(q)\to \mathcal W(c)$ if and only if $c_n\to c$. Also $V(q)\to1$ if and only if $c_n\to\infty$.
\end{thm}

\markit{Spreading each atom over its cell.}
Use the conditional model with odd part $3^s$ and put $\sigma=r/\sqrt{24}$. In the standard normal coordinate its histogram has density $H_n(z)=h_n(z/\sqrt{24})/\sqrt{24}$. By \eqref{osc} and \eqref{lone},
\[
 \int_{\R}|H_n(z)-\phi(z)|\dd z=O(1/r).
\]
Here $\int |T_n|$ is bounded independently of $n$ since $|g'(y)|\ll1/S(x)$ on the cell. Replacing $\phi$ by $H_n$ in \eqref{profile} therefore changes the supremum by $O(1/r)$, whatever the period.

\clearpage
For $c=q/\sigma$ average $F$ over the cells
\[
 J_k=\left[\frac{k-m-1/2}{\sigma},\frac{k-m+1/2}{\sigma}\right),
 \qquad h_k=\sigma\int_{J_k}F(z)\dd z .
\]
Then $0\le h_k\le1$ and $h_{k+q}=h_k$. Since $q$ successive cells cover a period, the mean of $F$ is $q^{-1}\sum_{a=0}^{q-1}h_a$. Writing $p_a=\wt P_s(a+q\Z)$ gives
\[
 \int_{\R}H_n(z)F(z)\dd z-\frac1c\int_0^c F(z)\dd z
  =\sum_{a=0}^{q-1}(p_a-1/q)h_a .
\]
Set $F=1$ on cells with $p_{k\bmod q}\ge1/q$ and zero elsewhere. This attains the model distance $\sum_a(p_a-1/q)_+$. Lemma~\ref{transfer} changes it by at most $\delta_n$. Removing the conditioning for $s=\ep$ costs at most $1-w_\ep=O(1/r)$. This proves \eqref{wrapresult}.

\markit{Changing the period.}
For $a\ge1$ the substitution $x=az$ takes tests of period $ac$ to tests of period $c$ and preserves their means. The positive and negative parts of $a\phi(az)-\phi(z)$ have equal integrals, each at most $a-1$ since $\phi(az)\le\phi(z)$. Thus $|\mathcal W(ac)-\mathcal W(c)|\le a-1$, giving continuity for $c>0$.

For the lower bound in \eqref{wrapbounds} take $F(x)=(1+\cos(2\pi x/c))/2$ and use the normal characteristic function. On $[0,c]$ the densities $\phi$ and $1/c$ are both at least $\phi(c)$, since $c\phi(c)\le\int_0^c\phi(x)\dd x\le1$. Their common mass gives the upper bound. Finally take the periodic extension of the indicator of $[-b,b)$ for $0<2b\le c$. The second moment of $Z$ gives
\[
 \mathcal W(c)\ge1-b^{-2}-2b/c .
\]
Letting $c\to\infty$ and then $b\to\infty$ gives $\mathcal W(c)\to1$.

\markit{Strict increase.}
Fix $0<c<d$ and put $a=c/d$. For a test $F$ of period $c$ with mean $\mu$ over one period, put $G(y)=\E F(y+aZ)$. Its mean is also $\mu$ by periodicity and Fubini's theorem. For fixed $y$ the function $x\mapsto F(y+ax)$ has period $d$ and mean $\mu$. Hence
\[
 L(y)=\mathcal W(d)+\mu-G(y)\ge0,\qquad \int_0^c L(y)\dd y=c\mathcal W(d).
\]
Take $Y'$ normal of mean zero and variance $1-a^2$, independent of $Z$, with density $p$. Then $Y'+aZ$ is standard normal. Since $p(y)\ge p(c)$ on $[0,c]$,
\[
 \mathcal W(d)-(\E F(Z)-\mu)=\E L(Y')\ge c p(c) \mathcal W(d).
\]
Taking the supremum over $F$ gives $\mathcal W(c)\le(1-cp(c))\mathcal W(d)<\mathcal W(d)$ by \eqref{wrapbounds}.

For $q=1$ the distance $V(q)$ is zero. By \eqref{wrapresult}, $\mathcal W(1/\sigma)\to0$, so monotonicity gives $\mathcal W(0+)=0$. This proves the bijection. Now \eqref{wrapresult} and continuity of $\mathcal W$ and its inverse prove both equivalences in Theorem~\ref{wrap}. In particular $q=\fl{c\sigma}+1$ gives $V(q)\to \mathcal W(c)$ for any prescribed $c>0$.

Finally \eqref{simple} gives uniformity in relative error when $q=o(r)$. This implies $V(q)\to0$, which in turn forces $q=o(r)$ by \eqref{wrapresult} and strict increase. Since $r^4/n\to48$, this proves \eqref{cutoff}.\hfill$\square$

\section{Verification}\label{verification}
The formalization uses Lean 4.35.0 and Mathlib. The counting argument draws on Ryan Pettry's formalization for Plasma AI \cite{p2}, in the version included in \cite{p3}.

The Gaussian variable in the code is $Z=\sqrt{24}\,U$. In \fn{Rates.lean}, \fn{remainder} is a fixed constant times $(1+\sqrt{\log r})/r^2$. In the residue theorems, \fn{none} denotes the unconditional law and \fn{some s} denotes conditioning on $Y=3^s$. The cutoff is expressed as $q^4/n\to0$.

The 474 local theorems use only \fn{propext}, \fn{Classical.choice} and \fn{Quot.sound} as axioms. The table lists the main results in the namespace \fn{OrderLaw}.

\clearpage
\begingroup\centering
\small
\renewcommand{\arraystretch}{1.0}
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean declarations\\
\midrule
Theorem~\ref{law}, expansion & \fn{order\_rate}, \fn{conditional\_rate}\\
Theorem~\ref{law}, total variation & \fn{tv\_rate}, \fn{tv\_exact}, \fn{tv\_strict}\\
Theorem~\ref{local}, odd part & \fn{exceptional\_rapid}, \fn{marker\_odd}, \fn{marker\_even}\\
Theorem~\ref{local}, local errors & \fn{local\_edgeworth}\\
Theorem~\ref{local}, most likely orders & \fn{mode\_bound}, \fn{modal\_height}, \fn{order\_modes}\\
Theorem~\ref{residue}, discrepancies & \fn{peak\_sharp}, \fn{total\_peak}, \fn{all\_bias}\\
Theorem~\ref{residue}, threshold & \fn{residue\_threshold}\\
Theorem~\ref{wrap}, limits & \fn{circle\_approx}, \fn{critical\_iff}, \fn{beyond\_iff}\\
Theorem~\ref{wrap}, bijection & \fn{wrap\_continuous}, \fn{wrap\_increasing}, \fn{unique\_period}\\
Theorem~\ref{wrap}, bounds & \fn{wrap\_lower}, \fn{wrap\_upper}, \fn{wrap\_wide}\\
Lemma~\ref{transfer} & \fn{coupling}, \fn{rapid\_loss}, \fn{transfer}, \fn{rapid\_cost}\\
Proposition~\ref{edgeprop} and \eqref{class} & \fn{edge\_bound}, \fn{cyclic\_edgeworth}\\
Section~\ref{variation}, integral estimates & \fn{area\_rate}, \fn{capture\_rate}\\
\bottomrule
\end{tabular}
\par\endgroup\vspace{8pt}

\noindent The decimal approximations following Theorem~\ref{law} are separate from the formal proof. To evaluate the constants, observe that
\[
 \left[g(x)\left(x^2+\frac{3x}{8}-\frac{1+6s}{24}\right)\right]'=-g(x)A_s(x).
\]
The accompanying program \fn{constants.py} brackets the real roots of $6s-A_s$ and bounds the Gaussian integrals using rational arithmetic. The theorems use the integrals in \eqref{tvlaw}.

\markit{Use of AI tools.}
The research, the programs and a draft of this paper were developed with the assistance of AI models. The main AI contributions to the proof came from GPT-6.2 Astra in the first version and OpenAI Codex (GPT-6) in this revision. The author is responsible for the content.
\begingroup
\renewcommand{\refname}{References}
\phantomsection
\pdfbookmark[1]{References}{refs}
\fontsize{10.2}{12.2}\selectfont

\endgroup
\thispagestyle{contact}
\end{document}